\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{olson}{Theorem (zero sums in $p$-groups~\cite{zero})}
\newtheorem{claim}{Claim}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\title{Certifying Divisibility of the Network Size\\ without Identifiers}
\hypersetup{pdftitle={Certifying Divisibility of the Network Size without Identifiers},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In anonymous local certification every vertex of a connected graph with $n$ vertices gets a label, sees the multiset of the labels of its neighbours, and accepts or rejects. There are no identifiers, and $n$ is not known. We study the property that $k$ divides $n$, for fixed $k\ge2$.
\begin{itemize}
\item Labels of $O(\log\log n)$ bits suffice for every fixed $k$. This matches the known lower bound and answers an open problem on the case $k\ge3$.
\item On graphs of degeneracy at most $D$ the labels have $O(\log(D+1))$ bits.
\item With one round of labels from a disprover and one round of answers from a prover, constant-size labels certify on graphs of bounded degeneracy that exactly one vertex is selected.
\item Every scheme for the property, with any set of labels, can be replaced by one in which the labels describe a flow and that accepts every labelling accepted before.
\end{itemize}
\end{abstract}

\section{Introduction}

In \emph{anonymous local certification} a prover gives every vertex of a connected graph with $n$ vertices a label. Every vertex sees its own label and the multiset of the labels of its neighbours, and accepts or rejects. There are no identifiers, and $n$ is not known to the vertices. A scheme certifies a property if every graph with the property has a labelling that all vertices accept, and no graph without the property has one. The \emph{size} is the largest number of bits of a label.

For even $n$ the optimal size is $\Theta(\log\log n)$~\cite{parity}. Whether $\Theta(\log\log n)$ is also the answer for divisibility by every fixed $k\ge3$ is Open problem~3 in~\cite{parity}. The lower bound is noted there for every fixed $k$. Theorem~\ref{thm:main} gives the matching upper bound, so the answer is yes.

\subsection*{Results}

\begin{theorem}\label{thm:main}
For every fixed $k\ge2$ there is an anonymous scheme with labels of $O(\log\log n)$ bits for the property ``$k$ divides $n$''.
\end{theorem}

\begin{theorem}\label{thm:deg}
For every fixed $k\ge2$ and $D\ge1$ the scheme of Theorem~\ref{thm:main} has accepted labels of $O(\log(D+1))$ bits on every connected $D$-degenerate graph in which $k$ divides $n$. The vertices do not know $D$.
\end{theorem}

For $k=2$ such a bound is proved in~\cite[Theorem~3]{parity}.

\begin{theorem}\label{thm:one}
Let some vertices of a connected graph be selected, where every vertex knows whether it is selected. Consider two rounds: first a disprover gives labels to the vertices, then a prover answers with labels. In this setting ``exactly one vertex is selected'' can be certified without identifiers by
\begin{itemize}
\item labels of constant size if the graphs are promised to have degeneracy at most $D$, for every fixed $D$;
\item labels of $O(\log\log n)$ bits on all graphs.
\end{itemize}
\end{theorem}

With constant-size labels, \cite{alt} places this language in the third level of the alternation hierarchy in the set model, and so also in the multiset model used here, and asks for its exact level. By Theorem~\ref{thm:one} it is in the second level of the multiset hierarchy when the graphs are restricted to a class of bounded degeneracy. So a proof that it is not in this level in general has to use graphs of unbounded degeneracy.

The upper bounds use labels that describe a flow. The last theorem says that this is no restriction. For a label set $L$, finite or infinite, and a function $f\colon L\times L\to\R/\Z$ with $f(a,b)=-f(b,a)$, the \emph{flow verifier} of $f$ accepts at a vertex $v$ with label $a$ if the sum of $f(a,b)$ over the labels $b$ of the neighbours of $v$ is $1/k$.

\begin{theorem}\label{thm:flow}
Let $k\ge2$, and suppose that some verifier with labels from a set $L$ certifies ``$k$ divides $n$'' on connected graphs without identifiers. Then some flow verifier with labels from the same set $L$ certifies it as well. It accepts every labelling of a connected graph that the first verifier accepts, so on every graph its labels need not be longer. The same holds if all graphs are promised to have maximum degree at most $\Delta$, or to be trees. The values of $f$ can be chosen in $\mathbb Q/\Z$.
\end{theorem}

The set $L$ may be infinite, for example the set of all bit strings, so the theorem covers label sizes that grow with $n$. The question how long the labels have to be is therefore a question about flows only.

Table~\ref{tab} compares the bounds with the previous ones, to our knowledge the best. For fixed $k$ the size is constant on every class of bounded degeneracy.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
Property ``$k$ divides $n$'' & Previous best bound & Here\\
\midrule
$k=2$, all graphs & $\Theta(\log\log n)$~\cite{parity} & \\
fixed $k\ge3$, all graphs & $\Omega(\log\log n)$~\cite{parity}; $O(\log n)$~\cite{local} & $O(\log\log n)$, so $\Theta(\log\log n)$\\
\addlinespace
$k=2$, degeneracy $D$ & $O(\log(D+1))$~\cite{parity} & \\
fixed $k\ge3$, maximum degree $\Delta$ & $O(\log\Delta)$~\cite{local} & \\
fixed $k\ge3$, degeneracy $D$ & constant on classes of bounded expansion~\cite{local} & $O(\log(D+1))$\\
\bottomrule
\end{tabular}
\caption{Label sizes in bits, without identifiers.}\label{tab}
\end{table}

\section{Scheme}\label{sec:scheme}

It is enough to treat prime powers, since $k$ divides $n$ if and only if every prime power in the factorization of $k$ does. So let $k=p^j$ for a prime $p$.

\paragraph{Verifier.} The label of a vertex has a number in $\{0,1,2\}$, called its layer, two colours, and a sending rule. An edge $vu$ with $\mathrm{layer}(u)=\mathrm{layer}(v)-1$ modulo $3$ is directed from $v$ to $u$, and $v$ sends the rational number $x(v,u)$ to $u$. It depends only on the rule of $v$ and the colours of $u$. There are three kinds of rules: send a given rational number to every such neighbour $u$, send a given integer to those whose first colour has a given value, or send a given integer to those whose second colour has a given value. The root sends nothing, which is the first rule with the number $0$. Other edges carry nothing. A vertex accepts if the amount that it sends minus the amount that it receives is an integer that is $1$ modulo $k$.

\paragraph{Soundness.} Every amount is sent once and received once. So the sum over all vertices of the sent amounts minus the received amounts is $0$. If all vertices accept, this sum is $n$ modulo $k$, so $k$ divides $n$.

\begin{lemma}[sharing]\label{lem:share}
Let $B$ be a bipartite graph with sides $S$ and $R$ and at most $n$ vertices, in which every $s\in S$ has degree $d_s\ge1$, and let integers $c_s$ be given. There are colours and sending rules of $O(\log\log n)$ bits such that every $s\in S$ sends an integer that is $c_s$ modulo $k$ in total, and every $r\in R$ receives an integer.
\end{lemma}

\paragraph{Completeness.} Let $k$ divide $n$. Choose a root, and let the layer of a vertex be its distance to the root modulo $3$. Go through the distance layers from the last one to the first. A vertex $v$ other than the root has received an integer $R_v$ from the next layer. It sends amounts to its neighbours in the previous layer by Lemma~\ref{lem:share} with $c_v=1+R_v$. The colours of the previous layer are chosen in this step, and its rules in the next step. In the end all vertices other than the root accept. The root sends nothing and has received an integer. Since all differences add up to $0$, its difference is $-(n-1)=1$ modulo $k$. With Lemma~\ref{lem:share} this proves Theorem~\ref{thm:main}.\qed

\section{Proof of the sharing lemma}\label{sec:share}

Let $K=\ceil{C\log^2n}$ for a large constant $C$. We may assume $0\le c_s<k$. A vertex $s\in S$ is \emph{small} if $d_s\le K$ and \emph{large} otherwise. The lemma follows from a theorem on zero sums.

\begin{olson}
Let $H$ be the product of cyclic groups of orders $p^{a_1},\dots,p^{a_m}$. Every sequence of more than $\sum_i(p^{a_i}-1)$ elements of $H$ has a nonempty subsequence with sum $0$.
\end{olson}

\paragraph{Small vertices with fractions.} Write $d_s=p^ad'$ where $p$ does not divide $d'$. Let $e_s\in\{0,\dots,k-1\}$ with $e_sd'=c_s$ modulo $k$, and let $q_s=e_s/p^a$. If $s$ sends $q_s$ to each of its neighbours, then it sends $d_sq_s=e_sd'$ in total, an integer that is $c_s$ modulo $k$.

Let $F$ be a maximal set of small vertices such that for every $r\in R$ the sum of $q_s$ over the neighbours $s\in F$ of $r$ is an integer. The empty set has this property, so $F$ exists. Every $s\in F$ sends $q_s$ to all its neighbours.

\paragraph{Small vertices with a colour.} Let $E$ be the set of the other small vertices. For $T\subseteq E$ let $N(T)$ be the set of its neighbours.

\begin{claim}\label{cl:hall}
$\abs T\le K\abs{N(T)}$ for all $T\subseteq E$.
\end{claim}

\begin{proof}
Let $p^b$ be the largest power of $p$ that is at most $K$. For $s\in T$ consider the vector that has the entry $q_s$ modulo $1$ at the neighbours of $s$ and $0$ at the other vertices of $N(T)$. It is an element of a product of $\abs{N(T)}$ cyclic groups of order $p^b$. If $\abs T>K\abs{N(T)}$, then by the theorem above there is a nonempty $T'\subseteq T$ for which these vectors add up to $0$. Then $F\cup T'$ has the property in the definition of $F$, which contradicts the maximality of $F$.
\end{proof}

By the claim and Hall's theorem every $s\in E$ can be assigned a neighbour $\rho(s)$ such that no vertex is used more than $K$ times. Let $J$ be the graph on $R$ in which $\rho(s)$ is joined to all other neighbours of $s$, for all $s\in E$. Every $X\subseteq R$ spans at most $K^2\abs X$ edges of $J$. So $J$ has a proper colouring $\chi$ with $2K^2+1$ colours, and no other neighbour of $s$ has the colour of $\rho(s)$. Vertices of $R$ that get no colour in this way have a default colour. The rule of $s$ names this colour, and $s$ sends $c_s$ to the neighbours with this colour. This is only $\rho(s)$.

\paragraph{Large vertices.} Every $r\in R$ gets a second colour, a pair of a part and a level, such that for every large $s$ some pair occurs at exactly one neighbour of $s$. Such pairs exist with $O(\log^2n)$ values in total: let $t=\ceil{C'\ln n}$, choose the part uniformly from $\{1,\dots,t\}$ and the level $i\ge1$ with probability $2^{-i}$, where all levels above $2+\log_2n$ are replaced by one common value that is not used below. By the Chernoff bound, all parts contain between $d_s/(2t)$ and $2d_s/t$ neighbours of $s$ with probability at least $1-1/(4n)$, for suitable $C$. Take $i\ge1$ with $1\le(d_s/t)2^{-i}<2$. In each part the number of neighbours of $s$ with level $i$ is binomial with mean between $1/2$ and $4$ and success probability at most $1/2$. So it is $1$ with at least constant probability. The parts are independent, so for suitable $C'$ with positive probability this happens in some part for every large $s$. The rule of $s$ names such a pair, and $s$ sends $c_s$ to the neighbour with this pair.

All numbers in the labels are at most polylogarithmic in $n$, for fixed $k$. Vertices in $E$ and large vertices send only integers, so every $r$ receives an integer. This proves Lemma~\ref{lem:share}.\qed

\section{Bounded degeneracy}\label{sec:deg}

\begin{proof}[Proof of Theorem~\ref{thm:deg}]
Let the graph be $D$-degenerate. Then every subgraph with $m$ vertices has at most $Dm$ edges. Use the proof of Lemma~\ref{lem:share} with $K=2D$ for the small vertices, and treat the large ones, now with $d_s>2D$, as follows.

Let $T$ be a set of large vertices. The subgraph of $B$ on $T\cup N(T)$ has more than $2D\abs T$ edges and at most $D(\abs T+\abs{N(T)})$. So $\abs T\le\abs{N(T)}$, and by Hall's theorem the large vertices $s$ have neighbours $\rho(s)$ that are all different.

Let $J$ be the graph on $R$ in which $\rho(s)$ is joined to all other neighbours of $s$, for all $s\in E$ and all large $s$. Let $X\subseteq R$, and let $T$ be the set of these $s$ with $\rho(s)\in X$. Then $\abs T\le(K+1)\abs X$. Every edge of $J$ inside $X$ comes from an edge of $B$ between $T$ and $X$, so there are at most $D(\abs T+\abs X)\le D(K+2)\abs X$ of them. So $J$ has a proper colouring with $O(D^2)$ colours. All vertices in $E$ and all large vertices send $c_s$ to $\rho(s)$, which they name by its colour. The denominators of the numbers $q_s$ are at most $2D$. So all labels have $O(\log(D+1))$ bits. The verifier is the same as before, since the labels contain the numbers in full.
\end{proof}

\section{Lower bound for every fixed \texorpdfstring{$k$}{k}}

The bound $\Omega(\log\log n)$ for every fixed $k\ge2$ is noted in~\cite{parity}. For general graphs it has a short proof with the splitting step of~\cite[Lemma~14]{parity}.

Take points $p_1,\dots,p_N$ and for all $1\le a<b\le N+1$ a vertex $[a,b)$ that is adjacent to $p_a,\dots,p_{b-1}$. This graph is connected, since $[1,N+1)$ is adjacent to all points. Add copies of the vertex $[1,2)$ until the number $n$ of vertices is divisible by $k$ and as large as wanted. Let a labelling be given that all vertices accept, with $r$ different labels. Give the pair $\{a,b\}$ the label of $[a,b)$ as its colour. If $N+1\ge3\cdot r!$, then there are $a<b<c$ whose three pairs have the same colour, by the multicolour Ramsey theorem for triangles. Replace the vertex $[a,c)$ by two vertices with the same label, one adjacent to $p_a,\dots,p_{b-1}$ and one to $p_b,\dots,p_{c-1}$. Every point sees what it saw before, and the two new vertices see what $[a,b)$ and $[b,c)$ see. So all vertices accept. The new graph has $n+1$ vertices, so it has a component whose size is not divisible by $k$, and this component is accepted, a contradiction. Hence $3\cdot r!>N+1$. With $N$ of order $\sqrt n$ this gives $r\log_2r=\Omega(\log n)$, so some label has at least $\log_2\log_2n-O(\log\log\log n)$ bits.

\section{One selected vertex}\label{sec:one}

This section proves Theorem~\ref{thm:one}. A graph has the property if for every choice of the disprover there is an answer of the prover that all vertices accept. It does not have the property if for some choice of the disprover every answer is rejected by some vertex. A vertex sees whether it is selected, its own labels, and the multiset of the labels of its neighbours.

\paragraph{At least one vertex is selected.} The disprover gives every vertex $v$ a bit $b(v)$. The prover answers with a label of Section~\ref{sec:scheme} for $k=2$. A vertex that is not selected accepts if the amount that it sends minus the amount that it receives is an integer with the parity of $b(v)$. Selected vertices always accept. The amounts are numbers in $\Q/2\Z$, and the amount on an edge depends only on the labels of its ends.

Suppose that no vertex is selected. The disprover sets $b(v)=1$ for one vertex and $b(v)=0$ for all others. If all vertices accepted, the sum of all differences would be odd. But it is $0$, for all labels.

Suppose that some vertex is selected. The prover takes a selected vertex as the root of the distance layers, and every other vertex $v$, selected or not, sends amounts by Lemma~\ref{lem:share} with $c_v=b(v)+R_v$, where $R_v$ is the integer that it has received. So all vertices that are not selected accept. By Lemma~\ref{lem:share} the labels have $O(\log\log n)$ bits, and by Section~\ref{sec:deg} they have $O(\log(D+1))$ bits on $D$-degenerate graphs.

\paragraph{Exactly one vertex is selected.} In addition the disprover gives every vertex $v$ a second bit $a(v)$, and the prover answers with a bit that has to be the same at all vertices. Neighbours compare it, and every selected vertex $v$ checks that it is equal to $a(v)$. This is the idea of~\cite[Lemma~11]{alt}. A vertex accepts if it accepts in both parts.
\begin{itemize}
\item If exactly one vertex $v$ is selected, the prover answers the first part as above and the second part with $a(v)$ everywhere.
\item If no vertex is selected, the disprover plays the bits $b$ above, and some vertex rejects in the first part.
\item If at least two vertices are selected, the disprover gives two of them different bits $a$. No common bit is equal to both, so some vertex rejects in the second part.\qed
\end{itemize}

\section{Every scheme is a flow}\label{sec:flow}

This section proves Theorem~\ref{thm:flow}.

\paragraph{Soundness.} Let $\lambda(v)$ be the label of $v$. In the sum of $f(\lambda(v),\lambda(u))$ over all ordered pairs of neighbours $v,u$ every edge contributes $0$. If all $n$ vertices accept, this sum is $n/k$ in $\R/\Z$. So $k$ divides $n$, for every $f$.

\paragraph{Finitely many types.} The type of a vertex is its label $a$ together with the numbers $t_b$ of its neighbours with label $b$. Let $\mathcal T$ be the set of all types that occur in a finite graph $H$, connected or not, without isolated vertices, in which the given verifier accepts at all vertices. Only finitely many labels occur in $\mathcal T$, and $L$ stands for the set of these labels in this part. Let $c\in\Z^{\mathcal T}$ count the types in $H$. For $y\in\Z^{\mathcal T}$ let
\begin{itemize}
\item $B(y)_{ab}$, for $a<b$ in a fixed order of $L$, be the sum of $y\cdot t_b$ over the types with label $a$ minus the sum of $y\cdot t_a$ over the types with label $b$;
\item $B(y)_{aa}$ be the sum of $y\cdot t_a$ over the types with label $a$, modulo $2$.
\end{itemize}
Counting edges gives $B(c)=0$.

\begin{claim}\label{cl:kernel}
If $B(y)=0$, then $k$ divides the sum of the entries of $y$.
\end{claim}

\begin{proof}
Let $x=Nc+y$ for a large $N$. By the verifier, $k$ divides the order of every component of $H$, so the sums of the entries of $x$ and $y$ are equal modulo $k$. We have $x>0$ and $B(x)=0$. So there is a multigraph $J$, possibly with loops, in which every type $\tau$ occurs exactly $x_\tau$ times: for $a<b$ the edges between the labels $a$ and $b$ have the same number of ends on both sides, and for $a=b$ the number of ends is even.

Let $e_1,\dots,e_m$ be the edges of $J$ with arbitrary directions. Take a number $M>2m$ of copies of the vertex set, with $M=1$ modulo $k$, numbered by $\Z/M\Z$. For every edge $e_i$ from $u$ to $v$ join the copy $z$ of $u$ to the copy $z+i$ of $v$, for all $z$. Since $1\le i,j\le m$ and $M>2m$, two different edges or a loop never give the same pair of vertices twice, and no copy is joined to itself. So the new graph is simple, every copy of a vertex has the type of this vertex, and the order is that of $J$ modulo $k$. All vertices accept. Each component is a connected graph with at least two vertices in which all vertices accept, so its order is divisible by $k$. Hence $k$ divides the order of $J$, which is the sum of the entries of $x$, and so also that of $y$.
\end{proof}

By the claim, the map that sends $y$ to (sum of the entries of $y$)$/k$ in $\R/\Z$ is $0$ on the kernel of $B$. So it factors through the image of $B$. Since $\R/\Z$ is divisible, it extends to a homomorphism on the whole target group of $B$. Let $f(a,b)$ for $a<b$ and $f(a,a)$ be its values on the generators, and $f(b,a)=-f(a,b)$. Then $f(a,a)$ has order at most $2$, so $f(a,a)=-f(a,a)$. The value on the unit vector of a type says that the flow verifier of $f$ accepts at every vertex of this type.

\paragraph{All types.} Now let $L$ be the whole label set again. By the last step, extended by $0$ to the labels that do not occur in $\mathcal T$, for every finite set $\mathcal T$ of types as above the functions $f$ that accept at all types in $\mathcal T$ form a closed nonempty subset of the space $(\R/\Z)^{L\times L}$, which is compact for every set $L$ by Tychonoff's theorem. The union of two such sets $\mathcal T$ is again one, for the disjoint union of the two graphs. So all these subsets have a common element $f$. It accepts every labelling that the given verifier accepts. Therefore the flow verifier of $f$ is complete, and by the first paragraph it is sound.

\paragraph{Values in $\mathbb Q/\Z$.} The proof uses only that $\R/\Z$ is divisible, and $\mathbb Q/\Z$ is divisible as well. For infinitely many types the homomorphism can be defined on the subgroup of the free abelian group over $L\times L$ that is generated by all $(a,b)+(b,a)$ and by the images of all types, and extended in one step. This needs no compactness.

\paragraph{Bounded degree.} If a bound on the maximum degree is promised, the proof is the same, because the new graph has the same degrees. More generally, the degrees can be promised to lie in any fixed set.

\paragraph{Trees.} If trees are promised, $f$ has a direct description. Let $uv$ be an edge of an accepted tree, with labels $a$ at $u$ and $b$ at $v$. Without this edge the tree has a part $P$ that contains $u$ and a part $Q$ that contains $v$. Consider a second accepted tree with such an edge $u'v'$ and parts $P'$ and $Q'$. Join $P$ and $Q'$ by the edge $uv'$. This is a tree, and all types are the same as before, so all vertices accept. So $k$ divides $|P|+|Q'|$, and also $|P'|+|Q'|$. Hence $|P|$ modulo $k$ depends only on $a$ and $b$. By symmetry the same holds for $|Q|$. Put $w(a,b)=|Q|$ modulo $k$ and $f(a,b)=-w(a,b)/k$, and $f(a,b)=0$ for pairs that do not occur at an edge of an accepted tree. Since $|P|+|Q|$ is divisible by $k$, we have $f(b,a)=-f(a,b)$. For a vertex $v$ the parts behind its neighbours and $v$ itself make up the whole tree, so $1$ plus the sum of $w(a,b)$ over the labels $b$ of its neighbours is $0$ modulo $k$. So the sum of $f(a,b)$ is $1/k$.\qed

\section{Lean formalization}

The folder \path{laif/anonymous-divisibility-certification/lean} of \url{https://github.com/ssenge/LAIF} has a formalization in Lean~4 (\path{leanprover/lean4:v4.36.0-rc1}) with Mathlib at revision \path{d875a8de5222}. It proves Theorem~\ref{thm:flow}, except for the statement on trees, for every label set, every $k\ge1$ and every condition on the degrees, without further assumptions. The functions $f$ have values in $\mathbb Q/\Z$ there. In the proof of Claim~\ref{cl:kernel} the copies of the vertex set are numbered by the group $(\Z/(2k+1)\Z)^H$, where $H$ is the set of half-edges, in place of $\Z/M\Z$. A further theorem gives for every $k\ge1$ a flow verifier with an infinite label set that certifies the property, so the assumption of the theorem can be met. The theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The other theorems of this paper are not formalized.

\section{Numerical checks}

Two scripts are in the folder \path{laif/anonymous-divisibility-certification/sim} of the same repository.

The script \path{div_check.py} builds the labels for random small graphs and for $k\in\{2,3,4,5,9\}$, and evaluates the verifier from the labels only. All vertices accept if and only if $k$ divides $n$. All three kinds of sending rules occur. The thresholds are small there, so the asymptotic constants are not tested. For Theorem~\ref{thm:one} the script builds the answers of the prover for random selections and random bits of the disprover, and all vertices accept. Without a selected vertex, and with one bit $1$, the labels that it builds are always rejected.

The script \path{flow_check.py} treats random labelled graphs with at most $4$ labels. It computes the integer kernel of the map $B$ of Section~\ref{sec:flow}. If some $y$ in the kernel has a sum of entries that is not divisible by $k$, it builds the simple graph of Claim~\ref{cl:kernel} and finds a component whose order is not divisible by $k$. Otherwise it solves for $f$ and checks the condition of the flow verifier exactly.

\section{Limits}

\begin{itemize}
\item Theorem~\ref{thm:one} uses multisets of labels. For the model in which a vertex sees only the set of the labels of its neighbours it makes no statement, and on graphs of unbounded degeneracy it does not give constant size.
\item Theorem~\ref{thm:flow} shows that a function $f$ exists. It does not say how to compute it from the given verifier, and it does not cover other promised classes, such as graphs of bounded degeneracy.
\item The number $k$ is fixed. The dependence of the label size on $k$ is not optimized.
\item For degeneracy $D$ the lower bound of~\cite{parity} for $k=2$ is $\Omega(\log\log D)$, so a gap remains.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}